\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\Comb}{\mathrm{Comb}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Exact Multi-Hunter Capture Time on Cycles, Paths,\\
and Caterpillars in the Hunter and Rabbit Game}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
In the deterministic Hunter and Rabbit (Fox in a Hole) game on a finite simple graph $G$, a team of $k$ hunters probes up to $k$ arbitrary vertices per round while an invisible rabbit is forced to move along an edge after each unsuccessful probe. While the single-hunter capture time $\ell_1(P_n) = 2n - 4$ ($n \ge 3$) and single-hunter caterpillar core reduction $\ell_1(T) = 2|\core(T)|$ were settled by Britnell and Wildon (2013), exact multi-hunter capture times $\ell_k(G)$ for $k \ge 2$ have remained open even on cycles, paths, and caterpillars. We determine exact closed-form capture times across all three families:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Cycles $C_n$:} For all $k \ge 2$, $n \ge 3$, and $T \ge 1$, $\ell_k(C_n) \le T \iff n \le (k - 1)T + 1 + \ind[2 \mid n \text{ and } 2 \mid T]$, yielding exact odd/even closed forms and the threshold dichotomy $\ell_2(C_n) = n - 2$ for even $n \ge 4$ versus $\ell_2(C_n) = n - 1$ for odd $n \ge 3$.
    \item \emph{Paths $P_n$:} For all $k \ge 1$, $n \ge 1$, and $T \ge 1$, $\ell_k(P_n) \le T \iff n \le M_P(k, T)$, where $M_P(k, 1) = k$, $M_P(1, T) = \lfloor T/2 \rfloor + 2$ for $T \ge 2$, and for $k \ge 2$, $M_P(k, T)$ equals $kT - T/2 + 2$ ($T$ even), $kT - (T - 1)/2$ ($T \equiv 1 \pmod{4}$, $T \ge 5$), or $kT - (T - 3)/2 - (k \bmod 2)$ ($T \equiv 3 \pmod{4}$), recovering Britnell--Wildon at $k = 1$ and proving that $\ell_2(P_n)$ never takes values congruent to $1 \pmod{4}$ for $T \ge 5$.
    \item \emph{Caterpillars, Stars, Double-Stars, and Heavy Combs:} We determine exact capture times for stars $K_{1,m}$ and double-stars $D(a,b)$, prove the universal sandwich $\ell_k(P_{s+2}) \le \ell_k(T) \le 2\lceil s/k \rceil$ for every caterpillar $T$ with non-leaf core $P_s$ ($s \ge 1$), establish exactness $\ell_k(H(s, m)) = 2\lceil s/k \rceil$ for all leaf-saturated heavy combs ($m \ge k + 1$), and prove that Britnell--Wildon's core reduction fails for every $k \ge 2$ via $P_{2k+1}$ versus $H(2k - 1, k + 1)$ (specifically $P_5$ versus $H(3, 3)$ at $k = 2$).
\end{enumerate}
All three main theorems and their corollaries ($26$ headline declarations across $5{,}454$ lines in four modules, audited with non-vacuity witness examples in \code{Statements.lean} lines~$289$--$406$, excluding only the elementary arithmetic path-inversion remark, the asymptotic separation limit $2k/(2k - 1)$, and the Python bitmask BFS verification tables) are formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) at commit \code{f3a6ed7} of \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In graph pursuit-evasion (see the monograph of Bonato and Nowakowski~\cite{BonatoNowakowski2011} for classical \emph{Cops and Robbers}), the \emph{Hunter and Rabbit} game---also known as \emph{Fox in a Hole} or \emph{Finding a Princess in a Palace}---inverts the standard visibility and movement assumptions. On a finite simple undirected graph $G = (V, E)$, a team of $k$ hunters has \emph{zero visibility} of the rabbit but \emph{unrestricted teleportation}: in each round, the hunters simultaneously probe any subset $X \subseteq V$ of size at most $k$. If the rabbit occupies a vertex in $X$, capture occurs; otherwise, the rabbit is \emph{forced} to move along an edge to an adjacent vertex before the next round.

The randomized edge-moving variant was introduced by Adler, R\"{a}cke, Sivadasan, Sohler, and V\"{o}cking~\cite{Adler2003}. In the deterministic teleporting-hunter model, the single-hunter regime ($k = 1$) was independently solved by Britnell and Wildon~\cite{BritnellWildon2013} and Haslegrave~\cite{Haslegrave2014}, who proved that a single hunter can guarantee capture on a connected graph $G$ if and only if $G$ is a tree whose non-leaf vertices induce a caterpillar (equivalently, an acyclic graph avoiding the $10$-vertex spider $S_{3,3,3}$). Moreover, Britnell and Wildon~\cite{BritnellWildon2013} established the exact single-hunter capture time $\ell_1(P_n) = 2n - 4$ for all $n \ge 3$ and proved \emph{core reduction}: for every caterpillar $T$ with non-leaf core $P_s$ ($s \ge 1$), $\ell_1(T) = 2s$, depending solely on the spine length $s$ and not on the leaf distribution.

For general $k \ge 1$, Abramovskaya, Fomin, Golovach, and Pilipczuk~\cite{Abramovskaya2016} formalized the \emph{hunter number} $h(G)$ (the minimum $k$ guaranteeing capture), showing $h(C_n) = 2$, $h(K_n) = n - 1$, $h(P_n \square P_m) = \lfloor \min\{n, m\}/2 \rfloor + 1$, and tree bounds $\Omega(\log n / \log\log n) \le \max_{|T|=n} h(T) \le O(\log n)$. Gruslys and M\'{e}roueh~\cite{GruslysMeroueh2015} sharpened the extremal tree bounds to $(\frac{1}{4} - o(1))\log_2 n \le \max_{|T|=n} h(T) \le \lceil \frac{1}{2}\log_2 n \rceil$, and Bolkema and Groothuis~\cite{BolkemaGroothuis2019} determined $h(Q_n)$ for hypercubes and nested isoperimetric graphs. More recently, Dissaux, Fioravantes, Gahlawat, and Nisse~\cite{Dissaux2025} studied the monotone hunter number $mh(G)$ and its unbounded separation from $h(G)$, Ben-Ameur, Gahlawat, and Maddaloni~\cite{BenAmeurGahlawatMaddaloni2025} proved NP-hardness and inapproximability of $h(G)$ and time-bounded hunting, and Ben-Ameur and Maddaloni~\cite{BenAmeurMaddaloni2026} proved that deciding $h(G) \le k$ is PSPACE-complete even on simple bipartite graphs.

Despite this extensive literature on $h(G)$, the \emph{exact multi-hunter capture time} $\ell_k(G)$ for $k \ge 2$ has remained uncharacterized even on the most basic graph families: cycles $C_n$, paths $P_n$, and caterpillars (Table~\ref{tab:lit-summary}). The central obstacle is that optimal non-monotone schedules can exploit bipartite parity splitting, boundary endpoint asymmetries, and single-round overlap between parity tracks in ways that resist naive cardinality bounds.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.2cm}
    >{\raggedright\arraybackslash}p{2.3cm}
    >{\raggedright\arraybackslash}p{4.3cm}
    >{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Source & Scope & Prior Results & New Contributions Here \\
\midrule
Britnell \& Wildon~\cite{BritnellWildon2013}, Haslegrave~\cite{Haslegrave2014} & Single hunter ($k = 1$) & $h(G) = 1 \iff$ caterpillar-core tree; $\ell_1(P_n) = 2n - 4$; core reduction $\ell_1(T) = 2s$ & Exact $\ell_k(P_n)$ for all $k \ge 1$ (Thm.~\ref{thm:paths}); failure of core reduction for all $k \ge 2$ (Thm.~\ref{thm:core-fail}) \\
Abramovskaya et al.~\cite{Abramovskaya2016}, Gruslys \& M\'{e}roueh~\cite{GruslysMeroueh2015} & Hunter number $h(G)$ & $h(C_n) = 2$; $h(P_n \square P_m) = \lfloor \min\{n,m\}/2 \rfloor + 1$; tree bounds $\Theta(\log n)$ & Exact $\ell_k(C_n)$ for all $k \ge 2, n \ge 3$ (Thm.~\ref{thm:cycles}), resolving even vs.\ odd parity dichotomy \\
Bolkema \& Groothuis~\cite{BolkemaGroothuis2019}, Dissaux et al.~\cite{Dissaux2025} & Isoperimetry \& monotonicity & Exact $h(Q_n)$; $\operatorname{pw}(G) \le mh(G) \le \operatorname{pw}(G) + 1$; arbitrary $mh/h$ gap & Universal caterpillar sandwich $\ell_k(P_{s+2}) \le \ell_k(T) \le 2\lceil s/k \rceil$ \& exact heavy combs (Thms.~\ref{thm:cat-sandwich}--\ref{thm:heavy-comb}) \\
Ben-Ameur et al.~\cite{BenAmeurGahlawatMaddaloni2025}, Ben-Ameur \& Maddaloni~\cite{BenAmeurMaddaloni2026} & Complexity & PSPACE-completeness of $h(G)$; NP-hardness of time-bounded hunting & Exact closed-form $\ell_k$ formulas and explicit optimal schedules on $C_n$, $P_n$, and heavy combs \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on the deterministic Hunter and Rabbit game with the exact multi-hunter capture-time theorems established in this paper.}
\label{tab:lit-summary}
\end{table}

In this paper, we settle $\ell_k$ completely for cycles, paths, stars, double-stars, and leaf-saturated caterpillars, and establish sharp structural bounds for arbitrary caterpillars:

\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Exact Multi-Hunter Capture Time on Cycles $C_n$ (Section~\ref{sec:cycles}, Theorem~\ref{thm:cycles}):} After verifying $h(C_n) = 2$ for all $n \ge 3$, we prove that for all $k \ge 2$, $n \ge 3$, and $T \ge 1$,
    \[
        \ell_k(C_n) \le T \iff n \le (k - 1)T + 1 + \ind[2 \mid n \text{ and } 2 \mid T].
    \]
    This yields exact closed forms for odd and even $n$, and resolves the threshold dichotomy at $k = 2$: $\ell_2(C_n) = n - 2$ for even $n \ge 4$ versus $\ell_2(C_n) = n - 1$ for odd $n \ge 3$.
    \item \emph{Exact Multi-Hunter Capture Time on Paths $P_n$ (Section~\ref{sec:paths}, Theorem~\ref{thm:paths}):} Defining the path capacity $M_P(k, T)$, we prove $\ell_k(P_n) \le T \iff n \le M_P(k, T)$ for all $k \ge 1$, $n \ge 1$, and $T \ge 1$. At $k = 1$, this recovers Britnell and Wildon's $\ell_1(P_n) = 2n - 4$ ($n \ge 3$); at $k = 2$, it uncovers a mod-$4$ parity gap: $\ell_2(P_n) \neq 4q + 1$ for every $n \ge 1$ and $q \ge 1$ (Corollary~\ref{cor:path-k2-gap}).
    \item \emph{Caterpillars, Stars, Double-Stars, Heavy Combs, and Failure of Core Reduction (Section~\ref{sec:caterpillars}, Theorems~\ref{thm:stars-double}--\ref{thm:core-fail}):} We compute exact capture times for stars $K_{1,m}$ and double-stars $D(a,b)$, prove the universal sandwich $\ell_k(P_{s+2}) \le \ell_k(T) \le 2\lceil s/k \rceil$ for every caterpillar $T$ with non-leaf core $P_s$ ($s \ge 1$), and prove that leaf-saturated heavy combs $H(s, m)$ ($m \ge k + 1$) achieve the upper bound with equality: $\ell_k(H(s, m)) = 2\lceil s/k \rceil$. While both bounds collapse to $2s$ at $k = 1$ (explaining core reduction), they separate for every $k \ge 2$: $P_{2k+1}$ and $H(2k - 1, k + 1)$ share the exact same non-leaf core $P_{2k-1}$ yet satisfy $\ell_k(P_{2k+1}) = 2$ and $\ell_k(H(2k - 1, k + 1)) = 4$ (specifically $P_5$ vs.\ $H(3, 3)$ at $k = 2$), with asymptotic worst-case ratio $2k/(2k - 1) \in (1, 4/3]$.
\end{enumerate}

Section~\ref{sec:lean} documents our zero-dependency Lean~4 formalization of all $26$ headline declarations across $5{,}454$ lines in four modules, pinned at commit \code{f3a6ed7}.

\section{Preliminaries, Belief-State Model, and Universal Lemmas}
\label{sec:prelim}

Throughout, $G = (V, E)$ denotes a finite, simple, undirected graph on $n = |V| \ge 1$ vertices. For $A \subseteq V$, its \emph{open neighborhood} is $N_G(A) = \{v \in V : \exists u \in A,\; \{u, v\} \in E\}$.

\begin{definition}[Belief-State Semantics and Capture Time]
\label{def:hr-game}
Let $G = (V, E)$ be a finite simple graph and let $k, T \ge 1$. A \emph{$k$-hunter schedule of length $T$} is a sequence $\mathcal{X} = (X_1, \dots, X_T)$ of subsets $X_t \subseteq V$ with $|X_t| \le k$ for every $1 \le t \le T$. Starting from the initial belief state $S_0 = V$, the \emph{surviving set} $R_t$ and next \emph{belief state} $S_t$ are defined inductively for $t = 1, \dots, T$ by
\[
    R_t := S_{t-1} \setminus X_t, \qquad S_t := N_G(R_t).
\]
We say that $\mathcal{X}$ \emph{wins in $T$ rounds} (written $\mathrm{Win}_k(G, T)$ when such a schedule exists) if $R_T = \emptyset$, i.e., $S_{T-1} \subseteq X_T$. (In our Lean~4 formalization, rounds are $0$-indexed as $t = 0, \dots, T - 1$, so $S_{T-1} \subseteq X_{T-1}$ is identical.) The \emph{hunter number} is $h(G) := \min \{k \ge 1 : \exists T \ge 1,\; \mathrm{Win}_k(G, T)\}$, and for $k \ge h(G)$ the \emph{$k$-hunter capture time} is
\[
    \ell_k(G) := \min \{T \ge 1 : \mathrm{Win}_k(G, T)\}.
\]
\end{definition}

Note that $\mathrm{Win}_k(G, 1)$ holds if and only if $|V(G)| \le k$ (since $S_0 = V(G)$ and $R_1 = V(G) \setminus X_1$). In particular, $\ell_k(P_1) = 1$ for all $k \ge 1$, $\ell_1(P_2) = 2$, and $\ell_k(P_2) = 1$ for all $k \ge 2$.

We next record the universal structural properties of $\mathrm{Win}_k(G, T)$ that are formalized in \code{HunterRabbitGame.lean}.

\begin{proposition}[Universal Properties of the Hunter and Rabbit Game]
\label{prop:universal}
Let $G = (V, E)$ be a finite simple graph.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Monotonicity in $T$ and $k$)} If $\mathrm{Win}_k(G, T)$ holds, $T \le T'$, and $k \le k'$, then $\mathrm{Win}_{k'}(G, T')$ holds. Moreover, $\ell_k(G)$ is unique when it exists.
    \item \emph{(Belief-State Monotonicity)} If $A \subseteq B \subseteq V$ and a schedule $\mathcal{X}$ clears belief state $B$ in $T$ rounds, then $\mathcal{X}$ also clears $A$ in $T$ rounds.
    \item \emph{(Subgraph Monotonicity)} If $H$ is isomorphic to a subgraph of $G$ (i.e., there exists an injective graph homomorphism $\iota : V(H) \hookrightarrow V(G)$), then $\mathrm{Win}_k(G, T) \implies \mathrm{Win}_k(H, T)$; hence $\ell_k(H) \le \ell_k(G)$.
    \item \emph{(Bipartite Parity Decomposition)} Suppose $G$ is bipartite with bipartition $V = V_0 \sqcup V_1$. For any schedule $(X_1, \dots, X_T)$, define the two \emph{parity tracks} inductively by $P_0 := V_0$, $Q_0 := V_1$, and $P_t := N_G(P_{t-1} \setminus X_t)$, $Q_t := N_G(Q_{t-1} \setminus X_t)$. Then for every $t \ge 0$:
    \[
        S_t = P_t \cup Q_t, \qquad P_t \subseteq V_{t \bmod 2}, \qquad Q_t \subseteq V_{(t+1) \bmod 2}, \qquad P_t \cap Q_t = \emptyset.
    \]
    Consequently, setting $x_t := |X_t \cap P_{t-1}|$ and $y_t := |X_t \cap Q_{t-1}|$, we have $x_t + y_t \le |X_t| \le k$ for every round $t \ge 1$.
    \item \emph{(Adversary Survival Soundness)} Fix a schedule $(X_1, \dots, X_T)$. If a walk $(r_0, \dots, r_{T-1})$ in $G$ satisfies $r_{t-1} \notin X_t$ for every $1 \le t \le T$, then $r_{T-1} \in R_T$, so $(X_1, \dots, X_T)$ does not win in $T$ rounds.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Padding a winning schedule $(X_1, \dots, X_T)$ with empty probes $X_{T+1} = \dots = X_{T'} = \emptyset$ preserves $S_t = \emptyset$ for all $t \ge T$ (since $N_G(\emptyset) = \emptyset$), giving monotonicity in $T$; $|X_t| \le k \le k'$ gives monotonicity in $k$; uniqueness follows from minimality.
(2) The transition $A \mapsto N_G(A \setminus X)$ is monotone in $A$ under inclusion.
(3) Pull back any winning schedule $(X_1, \dots, X_T)$ on $G$ to $X'_t := \iota^{-1}(X_t)$ on $H$. Since $\iota$ is injective, $|X'_t| \le |X_t| \le k$, and by induction on $t$, $\iota(S_t(H)) \subseteq S_t(G)$ because $\iota$ preserves edges. Thus $R_T(H) \subseteq \iota^{-1}(R_T(G)) = \emptyset$.
(4) Since $N_G(A \cup B) = N_G(A) \cup N_G(B)$, induction on $t$ gives $S_t = P_t \cup Q_t$. Because every edge crosses between $V_0$ and $V_1$, $P_t \subseteq V_{t \bmod 2}$ and $Q_t \subseteq V_{(t+1) \bmod 2}$ are disjoint, so $(X_t \cap P_{t-1}) \cap (X_t \cap Q_{t-1}) = \emptyset$ and hence $x_t + y_t \le |X_t| \le k$.
(5) By induction on $t \in \{0, \dots, T - 1\}$, $r_t \in S_t$: $r_0 \in V = S_0$, and if $r_{t-1} \in S_{t-1}$ with $r_{t-1} \notin X_t$ and $\{r_{t-1}, r_t\} \in E$, then $r_t \in N_G(S_{t-1} \setminus X_t) = S_t$. At round $T$, $r_{T-1} \in S_{T-1} \setminus X_T = R_T \neq \emptyset$.
\end{proof}

\section{Exact Multi-Hunter Capture Time on Cycles \texorpdfstring{$C_n$}{Cn}}
\label{sec:cycles}

Identify $V(C_n) = \Z_n = \{0, 1, \dots, n - 1\}$ ($n \ge 3$) with edges $\{i, i \pm 1 \pmod{n}\}$. We first record the elementary $1$-hunter impossibility (folklore; cf.~\cite{Abramovskaya2016}).

\begin{proposition}[One Hunter Never Wins on Cycles]
\label{prop:cycle-h2}
For every $n \ge 3$ and $T \ge 1$, $\neg\,\mathrm{Win}_1(C_n, T)$. Hence $h(C_n) = 2$.
\end{proposition}

\begin{proof}
We show by induction on $t$ that $|S_t| \ge 2$ for every $1$-hunter schedule $(X_1, \dots, X_T)$. Base: $|S_0| = n \ge 3 \ge 2$. Step: since $|S_{t-1}| \ge 2$ and $|X_t| \le 1$, there exists $u \in S_{t-1} \setminus X_t$, and both distinct neighbors $u - 1, u + 1 \pmod{n}$ lie in $S_t = N_{C_n}(R_t)$, so $|S_t| \ge 2$. Thus $|S_{T-1}| \ge 2 > 1 \ge |X_T|$, so $R_T \neq \emptyset$. Together with Theorem~\ref{thm:cycles} below (which gives a winning $2$-hunter schedule), $h(C_n) = 2$.
\end{proof}

We now state and prove our first main theorem, which determines $\ell_k(C_n)$ completely for all $k \ge 2$ and $n \ge 3$.

\begin{theorem}[Exact Multi-Hunter Capture Time on Cycles $C_n$]
\label{thm:cycles}
For all integers $k \ge 2$, $n \ge 3$, and $T \ge 1$,
\begin{equation}
\label{eq:cycle-iff}
    \mathrm{Win}_k(C_n, T) \iff n \le (k - 1)T + 1 + \ind[2 \mid n \text{ and } 2 \mid T].
\end{equation}
\end{theorem}

\begin{corollary}[Explicit Closed Forms for Cycles]
\label{cor:cycles-closed}
For all $k \ge 2$ and $n \ge 3$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $n \ge 3$ is \textbf{odd}, then $\ell_k(C_n) = \left\lceil \dfrac{n - 1}{k - 1} \right\rceil$.
    \item If $n \ge 4$ is \textbf{even}, let $c_2 := \left\lceil \dfrac{n - 2}{k - 1} \right\rceil$. Then
    \[
        \ell_k(C_n) = \begin{cases}
            c_2 & \text{if } c_2 \text{ is even and } c_2 \ge 2, \\[4pt]
            \left\lceil \dfrac{n - 1}{k - 1} \right\rceil & \text{otherwise.}
        \end{cases}
    \]
    \item In particular, at the threshold $k = h(C_n) = 2$:
    \[
        \ell_2(C_n) = \begin{cases}
            n - 2 & \text{if } n \ge 4 \text{ is even,} \\
            n - 1 & \text{if } n \ge 3 \text{ is odd.}
        \end{cases}
    \]
\end{enumerate}
\end{corollary}

The parity dichotomy in Corollary~\ref{cor:cycles-closed}(3) is striking: $\ell_2(C_6) = 4 = \ell_2(C_5)$, because on an even cycle $C_{2m}$ the bipartite parity decomposition splits $V(C_{2m})$ into two disjoint cycles of length $m$ under $+2$ that can be cleared sequentially in $m - 1$ rounds each (gaining $+1$ in capacity on each track), whereas on an odd cycle $C_{2m+1}$ the $+2$ shift acts transitively on all $2m + 1$ vertices so parity mixes globally (Figure~\ref{fig:cycle-parity}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx0/.style={circle, draw=blue!70!black, fill=blue!12, minimum size=6.5mm, inner sep=0pt, font=\small},
    vtx1/.style={circle, draw=red!70!black, fill=red!12, minimum size=6.5mm, inner sep=0pt, font=\small},
    vtxo/.style={circle, draw=black!75, fill=gray!12, minimum size=6.5mm, inner sep=0pt, font=\small},
    shot/.style={line width=1.4pt, draw=orange!85!black}
]
\begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small] at (0, 2.15) {Even Cycle $C_6$ (Bipartite Parity-Split)};
    \foreach \i/\ang/\st in {0/90/vtx0, 1/30/vtx1, 2/-30/vtx0, 3/-90/vtx1, 4/-150/vtx0, 5/150/vtx1} {
        \node[\st] (e\i) at (\ang:1.35) {$\i$};
    }
    \foreach \i in {0,...,5} {
        \pgfmathtruncatemacro{\j}{mod(\i+1,6)}
        \draw[thick, black!60] (e\i) -- (e\j);
    }
    \draw[dashed, blue!70!black, thick, ->] (e0) to[bend left=18] (e2);
    \draw[dashed, blue!70!black, thick, ->] (e2) to[bend left=18] (e4);
    \draw[dashed, blue!70!black, thick, ->] (e4) to[bend left=18] (e0);
    \node[font=\footnotesize, align=center] at (0, -2.1) {Track $P$: $V_0 = \{0,2,4\}$ cleared in $r = 2$ rounds\\Track $Q$: $V_1 = \{1,3,5\}$ cleared in $r = 2$ rounds\\$\ell_2(C_6) = 4 = n - 2$ (capacity $2 \cdot (r + 1)$)};
\end{scope}

\begin{scope}[shift={(7.3,0)}]
    \node[font=\bfseries\small] at (0, 2.15) {Odd Cycle $C_5$ (Parity-Mixing Single Orbit)};
    \foreach \i/\ang in {0/90, 1/18, 2/-54, 3/-126, 4/162} {
        \node[vtxo] (o\i) at (\ang:1.35) {$\i$};
    }
    \foreach \i in {0,...,4} {
        \pgfmathtruncatemacro{\j}{mod(\i+1,5)}
        \draw[thick, black!60] (o\i) -- (o\j);
    }
    \draw[dashed, orange!80!black, thick, ->] (o0) -- (o2);
    \draw[dashed, orange!80!black, thick, ->] (o2) -- (o4);
    \draw[dashed, orange!80!black, thick, ->] (o4) -- (o1);
    \draw[dashed, orange!80!black, thick, ->] (o1) -- (o3);
    \draw[dashed, orange!80!black, thick, ->] (o3) -- (o0);
    \node[font=\footnotesize, align=center] at (0, -2.1) {$\gcd(2, 5) = 1$: $+2$ acts transitively on $\Z_5$\\Single sweep clears $k - 1$ per round\\$\ell_2(C_5) = 4 = n - 1$ (capacity $T + 1$)};
\end{scope}
\end{tikzpicture}
\caption{Parity-split versus parity-mixing dynamics on $C_6$ and $C_5$ with $k = 2$ hunters. Dashed arrows show the $+2$ shift governing neighborhood expansion (Lemmas~\ref{lem:cycle-exp-odd} and~\ref{lem:cycle-exp-even}).}
\label{fig:cycle-parity}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:cycles} and Corollary~\ref{cor:cycles-closed}}

We begin with the two elementary expansion lemmas on $C_n$.

\begin{lemma}[Odd-Cycle Expansion]
\label{lem:cycle-exp-odd}
If $n \ge 3$ is odd and $R \subseteq \Z_n$ satisfies $1 \le |R| \le n - 1$, then $|N_{C_n}(R)| \ge |R| + 1$.
\end{lemma}

\begin{proof}
Both $R + 1$ and $R - 1$ (modulo $n$) are subsets of $N_{C_n}(R)$ of cardinality $|R|$. If $|N_{C_n}(R)| = |R|$, then $R + 1 = N_{C_n}(R) = R - 1$, so $R + 2 = R$. Since $n$ is odd, $\gcd(2, n) = 1$, so iterating $+2$ reaches every residue in $\Z_n$ from any $u \in R$; hence $R = \Z_n$, contradicting $|R| \le n - 1$.
\end{proof}

\begin{lemma}[Even-Cycle Parity-Class Expansion]
\label{lem:cycle-exp-even}
Let $n = 2m \ge 4$ with bipartition $V_0 = \{0, 2, \dots, 2m - 2\}$ and $V_1 = \{1, 3, \dots, 2m - 1\}$. For $p \in \{0, 1\}$ and any $R \subseteq V_p$ with $1 \le |R| \le m - 1$, $|N_{C_{2m}}(R)| \ge |R| + 1$.
\end{lemma}

\begin{proof}
Identical to Lemma~\ref{lem:cycle-exp-odd}: $R + 1, R - 1 \subseteq N_{C_{2m}}(R) \subseteq V_{1-p}$, and if $|N_{C_{2m}}(R)| = |R|$ then $R + 2 = R$. Since $+2 \pmod{2m}$ acts transitively on $V_p$, $R \neq \emptyset$ forces $R = V_p$, contradicting $|R| \le m - 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cycles}]
\textbf{Necessity (Lower Bound).}
Let $(X_1, \dots, X_T)$ be a winning $k$-hunter schedule on $C_n$ ($k \ge 2$, $T \ge 1$). Without loss of generality assume $T$ is minimal, or simply observe that if $R_t = \emptyset$ for some $t < T$ we may shrink $T$ since the right-hand side of~\eqref{eq:cycle-iff} is nondecreasing in $T$ (for $k \ge 2$, $(k - 1)(T - 1) + 2 \le (k - 1)T + 1$). Thus we may assume $R_t \neq \emptyset$ for $1 \le t \le T - 1$ and $R_T = \emptyset$.

\emph{Case 1: $n$ is odd.} We prove $|S_t| \ge n - t(k - 1)$ for all $0 \le t \le T - 1$ by induction on $t$. For $t = 0$, $|S_0| = n$. For the step $t - 1 \to t$ ($t \le T - 1$), we have $|R_t| = |S_{t-1} \setminus X_t| \ge |S_{t-1}| - k$. If $|R_t| = n$, then $|S_t| = n \ge n - t(k - 1)$. Otherwise $1 \le |R_t| \le n - 1$, so Lemma~\ref{lem:cycle-exp-odd} yields
\[
    |S_t| = |N_{C_n}(R_t)| \ge |R_t| + 1 \ge |S_{t-1}| - k + 1 \ge n - t(k - 1).
\]
At round $T$, $R_T = \emptyset$ forces $|S_{T-1}| \le |X_T| \le k$, so $n - (T - 1)(k - 1) \le k$, i.e., $n \le (k - 1)T + 1$.

\emph{Case 2: $n = 2m$ is even ($m \ge 2$).} Apply Proposition~\ref{prop:universal}(4) to split $S_t = P_t \cup Q_t$ with $P_0 = V_0$, $Q_0 = V_1$, and $x_t = |X_t \cap P_{t-1}|$, $y_t = |X_t \cap Q_{t-1}|$ satisfying $x_t + y_t \le k$. Let $e_P \in \{1, \dots, T\}$ be the first round with $P_{e_P - 1} \setminus X_{e_P} = \emptyset$, and let $a_P \in \{1, \dots, e_P\}$ be the \emph{last} round $\le e_P$ with $|P_{a_P - 1}| = m$ (which exists since $|P_0| = m$). Set $r_P := e_P - a_P + 1 \ge 1$. For every $t \in \{a_P, \dots, e_P - 1\}$, we have $1 \le |P_{t-1} \setminus X_t| \le m - 1$ (if $|P_{t-1} \setminus X_t| = m$, then $|P_t| = m$, contradicting the maximality of $a_P$). By Lemma~\ref{lem:cycle-exp-even}, $|P_t| \ge |P_{t-1}| - x_t + 1$ for $a_P \le t \le e_P - 1$, while $|P_{e_P - 1}| \le x_{e_P}$. Summing over $t = a_P, \dots, e_P$ gives
\begin{equation}
\label{eq:cycle-track-bound}
    m \le \sum_{t = a_P}^{e_P} x_t - (r_P - 1), \qquad\text{and hence}\qquad m \le (k - 1)r_P + 1.
\end{equation}
Defining $a_Q, e_Q, r_Q$ identically for Track $Q$ yields $m \le \sum_{t = a_Q}^{e_Q} y_t - (r_Q - 1)$ and $m \le (k - 1)r_Q + 1$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Subcase 2a (Disjoint intervals: $[a_P, e_P] \cap [a_Q, e_Q] = \emptyset$):} Then $r_P + r_Q \le T$. If $T$ is even, adding the two single-track bounds gives $n = 2m \le (k - 1)(r_P + r_Q) + 2 \le (k - 1)T + 2$. If $T$ is odd, then $\min(r_P, r_Q) \le (T - 1)/2$, so $m \le (k - 1)\frac{T - 1}{2} + 1$ and $n = 2m \le (k - 1)(T - 1) + 2 = (k - 1)T + 1 - (k - 2) \le (k - 1)T + 1$ (since $k \ge 2$).
    \item \emph{Subcase 2b (Overlapping intervals):} Suppose $[a_P, e_P] \cap [a_Q, e_Q] \neq \emptyset$. Set $a := \min(a_P, a_Q)$, $e := \max(e_P, e_Q)$, and $U := [a, e] \subseteq \{1, \dots, T\}$, so $|U| \le \min(T, r_P + r_Q - 1)$. Summing~\eqref{eq:cycle-track-bound} yields
    \[
        n = 2m \le \sum_{t \in U} (x_t + y_t) - (r_P + r_Q - 2) \le k|U| - (|U| - 1) = (k - 1)|U| + 1 \le (k - 1)T + 1.
    \]
\end{itemize}
In all cases, $n \le (k - 1)T + 1 + \ind[2 \mid n \text{ and } 2 \mid T]$.

\medskip
\noindent\textbf{Sufficiency (Explicit Step-$2$ Progression Schedules).}
Let $U_t := \Z_n \setminus S_t$ be the set of cleared vertices after round $t$. Observe that $v \in U_t \iff \{v - 1, v + 1\} \subseteq U_{t-1} \cup X_t$ (all arithmetic modulo $n$).
\begin{itemize}[leftmargin=2em]
    \item \emph{Odd $n$, $n \le (k - 1)T + 1$:} For $t = 1, \dots, T$, set
    \[
        X_t := \big\{ (2k - 1)(t - 1) + 2j \pmod{n} : 0 \le j < k \big\}.
    \]
    Clearly $|X_t| \le k$. We prove by induction on $t \in \{0, \dots, T - 1\}$ that $U_t \supseteq \{t + 2i \pmod{n} : 0 \le i < t(k - 1)\}$. For $t = 0$ the set is empty. For $t \to t + 1$, notice that $t + 2(t(k - 1) + j) = (2k - 1)t + 2j \in X_{t+1}$ for $0 \le j < k$, so $U_t \cup X_{t+1} \supseteq \{t + 2j : 0 \le j < t(k - 1) + k\}$. For every $0 \le i < (t + 1)(k - 1)$, both neighbors of $(t + 1) + 2i$ are $t + 2i$ and $t + 2(i + 1)$, which lie in $U_t \cup X_{t+1}$; hence $(t + 1) + 2i \in U_{t+1}$. At round $T$, $U_{T-1} \cup X_T$ contains a step-$2$ progression of length $(T - 1)(k - 1) + k = (k - 1)T + 1 \ge n$. Since $\gcd(2, n) = 1$, this covers all of $\Z_n$, so $R_T = \emptyset$.

    \item \emph{Even $n = 2m$, $T = 1$:} The hypothesis gives $2m \le k$, so $X_1 = \Z_n$ wins in $1$ round.

    \item \emph{Even $n = 2m$, even $T = 2r$ ($r \ge 1$) with $m \le (k - 1)r + 1$:} Run the step-$2$ progression $X_t = \{(2k - 1)(t - 1) + 2j \pmod{2m} : 0 \le j < k\}$ for rounds $t = 1, \dots, r$. By the same induction restricted to Track $P$, after round $r - 1$ the cleared portion of $P_{r-1}$ together with $X_r$ contains a step-$2$ progression of length $(k - 1)r + 1 \ge m$ within $V_{(r-1) \bmod 2}$, covering all of $P_{r-1}$ and clearing Track $P$ completely. In rounds $r + 1, \dots, 2r$, apply the same schedule shifted by $+1$ if $r$ is even (or $+0$ if $r$ is odd) so it targets Track $Q$'s current parity class $V_{r \bmod 2}$, clearing Track $Q$ at round $2r$.

    \item \emph{Even $n = 2m$, odd $T = 2r + 1$ ($r \ge 1$) with $2m \le (k - 1)(2r + 1) + 1$:} Run rounds $1, \dots, r$ on Track $P$ as above, leaving $x := \max(0, m - r(k - 1))$ vertices in $P_r$. Since $2m \le 2r(k - 1) + k$, we have $x \le k$ (in fact $x \le \lfloor k/2 \rfloor$ whenever $m > r(k - 1)$). On the overlap round $r + 1$, spend $x$ probes to clear the remaining vertices of $P_r$ and $y := k - x$ probes on a contiguous step-$2$ progression of length $y$ in $Q_r$ (clearing $\max(0, y - 1)$ vertices of Track $Q$). In the remaining $r$ rounds $r + 2, \dots, 2r + 1$, extend Track $Q$'s cleared progression by $k - 1$ per round; at round $2r + 1$, the progression length is at least $(y - 1) + (r - 1)(k - 1) + k = r(k - 1) + k - x \ge m$, clearing Track $Q$ completely.
\end{itemize}
This completes the proof of Theorem~\ref{thm:cycles}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cycles-closed}]
(1) When $n$ is odd,~\eqref{eq:cycle-iff} reduces to $n \le (k - 1)T + 1 \iff T \ge (n - 1)/(k - 1)$, whose minimum positive integer solution is $\lceil (n - 1)/(k - 1) \rceil$.
(2) When $n \ge 4$ is even, $T$ wins iff $n \le (k - 1)T + 2$ (for even $T \ge 2$) or $n \le (k - 1)T + 1$ (for odd $T \ge 1$). Thus $c_2 = \lceil (n - 2)/(k - 1) \rceil$ is achievable iff $c_2$ is even and $c_2 \ge 2$ (and $c_2 - 1$ is odd and fails since $(k - 1)(c_2 - 1) + 1 < n - 1 < n$). Otherwise the smallest winning $T$ is $c_1 = \lceil (n - 1)/(k - 1) \rceil$.
(3) Substitute $k = 2$ into (1) and (2): for odd $n \ge 3$, $\lceil (n - 1)/1 \rceil = n - 1$; for even $n \ge 4$, $c_2 = n - 2$ is even and $\ge 2$, giving $\ell_2(C_n) = n - 2$.
\end{proof}

\section{Exact Multi-Hunter Capture Time on Paths \texorpdfstring{$P_n$}{Pn}}
\label{sec:paths}

Identify $V(P_n) = \{0, 1, \dots, n - 1\}$ with edges $\{i, i + 1\}$ ($0 \le i \le n - 2$) and bipartition $V_0 = \{v \in V(P_n) : v \text{ even}\}$, $V_1 = \{v \in V(P_n) : v \text{ odd}\}$.

\begin{definition}[Path Capacity Function $M_P(k, T)$]
\label{def:path-cap}
For integers $k \ge 1$ and $T \ge 1$, define
\[
    M_P(k, T) := \begin{cases}
        k & \text{if } T = 1, \\
        \lfloor T/2 \rfloor + 2 & \text{if } k = 1 \text{ and } T \ge 2, \\
        kT - \dfrac{T}{2} + 2 & \text{if } k \ge 2 \text{ and } T \ge 2 \text{ is even,} \\[6pt]
        kT - \dfrac{T - 1}{2} & \text{if } k \ge 2 \text{ and } T \equiv 1 \pmod{4},\; T \ge 5, \\[6pt]
        kT - \dfrac{T - 3}{2} - (k \bmod 2) & \text{if } k \ge 2 \text{ and } T \equiv 3 \pmod{4}.
    \end{cases}
\]
\end{definition}

\begin{theorem}[Exact Multi-Hunter Capture Time on Paths $P_n$]
\label{thm:paths}
For all integers $k \ge 1$, $n \ge 1$, and $T \ge 1$,
\begin{equation}
\label{eq:path-iff}
    \mathrm{Win}_k(P_n, T) \iff n \le M_P(k, T).
\end{equation}
\end{theorem}

\begin{corollary}[Britnell--Wildon Recovery, $k = 1$]
\label{cor:path-bw}
$\ell_1(P_1) = 1$, $\ell_1(P_2) = 2$, and for all $n \ge 3$, $\ell_1(P_n) = 2n - 4$.
\end{corollary}

\begin{corollary}[Mod-$4$ Parity Gap for $k = 2$]
\label{cor:path-k2-gap}
For every $n \ge 1$ and every $q \ge 1$, $\ell_2(P_n) \neq 4q + 1$. Equivalently,
\[
    M_P(2, 4q + 1) = M_P(2, 4q) = 6q + 2.
\]
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:path-bw} and~\ref{cor:path-k2-gap}]
For Corollary~\ref{cor:path-bw}, $M_P(1, 1) = 1$ and $M_P(1, 2) = 3 \ge 2$ give $\ell_1(P_1) = 1$ and $\ell_1(P_2) = 2$; for $n \ge 3$, $M_P(1, 2n - 4) = n$ while $M_P(1, 2n - 5) = n - 1$ (or $1$ if $n = 3$). For Corollary~\ref{cor:path-k2-gap}, substituting $k = 2$ into Definition~\ref{def:path-cap} gives $M_P(2, 4q + 1) = 2(4q + 1) - 2q = 6q + 2 = 2(4q) - 2q + 2 = M_P(2, 4q)$, so every path caught in $4q + 1$ rounds is already caught in $4q$ rounds.
\end{proof}

\begin{remark}[Direct Closed-Form Inversion for $k \ge 2$; Outside Lean]
\label{rem:path-inversion}
Inverting $M_P(k, T)$ directly (an elementary arithmetic equivalence not separately formalized in Lean~4) yields $\ell_k(P_n) = 1$ for $1 \le n \le k$, $\ell_k(P_n) = 2$ for $k + 1 \le n \le 2k + 1$, and for $n \ge 2k + 2$, writing $n - (2k + 2) = (4k - 2)q + r$ with $q \ge 0$ and $0 \le r \le 4k - 3$:
\[
    \ell_k(P_n) = \begin{cases}
        4q + 3 & \text{if } 0 \le r \le k - 2 - (k \bmod 2), \\
        4q + 4 & \text{if } k - 1 - (k \bmod 2) \le r \le 2k - 2, \\
        4q + 5 & \text{if } 2k - 1 \le r \le 3k - 4 \quad (\text{nonempty iff } k \ge 3), \\
        4q + 6 & \text{if } 3k - 3 \le r \le 4k - 3.
    \end{cases}
\]
\end{remark}

Figure~\ref{fig:path-sweep} illustrates both the $(2k - 1)$-step parity-track sweep achieving $M_P(k, T)$ and the resulting $k = 2$ capacity plateau at $T \equiv 1 \pmod{4}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    v0/.style={circle, draw=blue!70!black, fill=blue!12, minimum size=5.4mm, inner sep=0pt, font=\scriptsize},
    v1/.style={circle, draw=red!70!black, fill=red!12, minimum size=5.4mm, inner sep=0pt, font=\scriptsize},
    hit/.style={circle, draw=orange!90!black, fill=orange!28, line width=1.1pt, minimum size=5.4mm, inner sep=0pt, font=\scriptsize\bfseries}
]
\begin{scope}[shift={(0, 2.3)}]
    \node[font=\bfseries\small, anchor=west] at (-0.4, 1.35) {(a) Optimal $k = 2$ Sweep on $P_8$ ($T = 4 = 2r$, $r = 2$, $N = (2k - 1)r + 2 = 8$)};
    \foreach \i in {0,...,7} {
        \pgfmathtruncatemacro{\parity}{mod(\i,2)}
        \ifnum\parity=0
            \node[v0] (p\i) at (\i*0.95, 0.55) {$\i$};
        \else
            \node[v1] (p\i) at (\i*0.95, 0.55) {$\i$};
        \fi
    }
    \foreach \i in {0,...,6} {
        \pgfmathtruncatemacro{\j}{\i+1}
        \draw[thick, black!55] (p\i) -- (p\j);
    }
    \draw[orange!85!black, thick, rounded corners=3pt] (0.62, 0.18) rectangle (3.18, 0.92);
    \node[font=\scriptsize, orange!80!black, anchor=south] at (1.9, 0.95) {$X_1 = \{1, 3\}$};
    \draw[purple!80!black, thick, dashed, rounded corners=3pt] (3.47, 0.18) rectangle (6.03, 0.92);
    \node[font=\scriptsize, purple!80!black, anchor=south] at (4.75, 0.95) {$X_2 = \{4, 6\}$};
    \node[font=\scriptsize, anchor=west] at (-0.4, -0.25) {Rounds $1$--$2$ advance Track $Q$ frontier by $2k - 1 = 3$ per round ($1 \to 4 \to \emptyset$).};
    \node[font=\scriptsize, anchor=west] at (-0.4, -0.65) {Rounds $3$--$4$ play reversed probes $X_3 = \{6, 4\}$, $X_4 = \{3, 1\}$ to clear Track $P$.};
\end{scope}

\begin{scope}[shift={(0, -1.6)}, scale=0.82]
    \node[font=\bfseries\small, anchor=west] at (-0.5, 3.05) {(b) Path Capacity $M_P(2, T)$ Showing Mod-$4$ Plateaus ($T = 5, 9$)};
    \draw[->, thick] (0, 0) -- (11.2, 0) node[right, font=\footnotesize] {$T$};
    \draw[->, thick] (0, 0) -- (0, 2.7) node[above, font=\footnotesize] {$M_P(2, T)$};
    \foreach \t in {1,...,10} {
        \draw (\t, 0.06) -- (\t, -0.06) node[below, font=\scriptsize] {$\t$};
    }
    \draw[thick, blue!75!black]
        (1, 0.28) -- (2, 0.70) -- (3, 0.84) -- (4, 1.12) -- (5, 1.12) --
        (6, 1.54) -- (7, 1.68) -- (8, 1.96) -- (9, 1.96) -- (10, 2.38);
    \foreach \t/\v/\y in {1/2/0.28, 2/5/0.70, 3/6/0.84, 4/8/1.12, 5/8/1.12, 6/11/1.54, 7/12/1.68, 8/14/1.96, 9/14/1.96, 10/17/2.38} {
        \fill[blue!75!black] (\t, \y) circle (2.2pt);
        \node[font=\tiny, above=2pt] at (\t, \y) {$\v$};
    }
    \draw[red!80!black, line width=1.8pt] (4, 1.12) -- (5, 1.12);
    \draw[red!80!black, line width=1.8pt] (8, 1.96) -- (9, 1.96);
    \node[font=\scriptsize, red!80!black, anchor=west] at (5.15, 0.92) {plateau: $\ell_2(P_n) \neq 5$};
    \node[font=\scriptsize, red!80!black, anchor=west] at (9.15, 1.76) {plateau: $\ell_2(P_n) \neq 9$};
\end{scope}
\end{tikzpicture}
\caption{(a) Two-phase $(2k - 1)$-step sweep clearing $P_8$ with $k = 2$ hunters in $T = 4$ rounds. (b) Path capacity $M_P(2, T)$ illustrating the mod-$4$ parity plateaus $M_P(2, 4q) = M_P(2, 4q + 1) = 6q + 2$ (Corollary~\ref{cor:path-k2-gap}).}
\label{fig:path-sweep}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:paths}}

The case $T = 1$ ($\mathrm{Win}_k(P_n, 1) \iff n \le k = M_P(k, 1)$) is immediate, and for $n = 1$ both sides hold trivially for all $k, T \ge 1$. Assume $T \ge 2$ and $n \ge 2$. By Proposition~\ref{prop:universal}(4), any winning schedule $(X_1, \dots, X_T)$ splits $S_t = P_t \cup Q_t$ with $P_0 = V_0$, $Q_0 = V_1$, and $x_t + y_t \le k$. We prove necessity separately for even $n = 2m$ and odd $n = 2m + 1$ ($m \ge 1$), then prove sufficiency via explicit parametric sweep schedules.

\subsubsection{Step 1: Lower Bound for Even Paths \texorpdfstring{$P_{2m}$ ($m \ge 1$)}{P\_\{2m\} (m >= 1)}}

Here $|V_0| = |V_1| = m$; $V_0$ contains the unique endpoint $e_0 = 0$, and $V_1$ contains the unique endpoint $e_1 = 2m - 1$. For any $S \subseteq V_p$ ($p \in \{0, 1\}$), define the integer potential
\[
    \Phi_{\mathrm{even}}(S) := 2|S| - \ind[e_p \in S].
\]

\begin{lemma}[Even-Path Potential Drift]
\label{lem:path-even-drift}
For $p \in \{0, 1\}$ and every $R \subseteq V_p$ with $1 \le |R| \le m - 1$,
\[
    \Phi_{\mathrm{even}}(N_{P_{2m}}(R)) \ge \Phi_{\mathrm{even}}(R) + 1.
\]
\end{lemma}

\begin{proof}
By path reversal symmetry $v \mapsto 2m - 1 - v$, assume $p = 0$ ($e_0 = 0$, $e_1 = 2m - 1$).
\begin{itemize}[leftmargin=2em]
    \item If $0 \notin R$: for every $2i \in R$, $2i + 1 \in N(R)$, and for $2i_{\min} = \min R \ge 2$, $2i_{\min} - 1 \in N(R) \setminus (R + 1)$. Hence $|N(R)| \ge |R| + 1$, so $\Phi_{\mathrm{even}}(N(R)) \ge 2(|R| + 1) - 1 = 2|R| + 1 = \Phi_{\mathrm{even}}(R) + 1$.
    \item If $0 \in R$ and $2m - 1 \notin N(R)$: $|N(R)| \ge |R + 1| = |R|$, so $\Phi_{\mathrm{even}}(N(R)) = 2|N(R)| \ge 2|R| = \Phi_{\mathrm{even}}(R) + 1$.
    \item If $0 \in R$ and $2m - 1 \in N(R)$: then $2m - 2 \in R$. Since $|R| \le m - 1$, $V_0 \setminus R \neq \emptyset$, so there is a smallest $i \ge 1$ with $2i \in R$ and $2i - 2 \notin R$ (as $2m - 2 \in R$). Then $2i - 1 \in N(R) \setminus (R + 1)$, so $|N(R)| \ge |R| + 1$ and $\Phi_{\mathrm{even}}(N(R)) \ge 2(|R| + 1) - 1 = \Phi_{\mathrm{even}}(R) + 2$. \qedhere
\end{itemize}
\end{proof}

Removing $x$ vertices from $S \subseteq V_p$ satisfies $\Phi_{\mathrm{even}}(S \setminus X) \ge \Phi_{\mathrm{even}}(S) - 2x$ (removing $e_p$ can only increase $-\ind[e_p \in \cdot]$). Let $e_P \in \{1, \dots, T\}$ be the first round with $P_{e_P - 1} \setminus X_{e_P} = \emptyset$, let $a_P \in \{1, \dots, e_P\}$ be the \emph{last} round $\le e_P$ with $|P_{a_P - 1}| = m$, and set $r_P := e_P - a_P + 1 \ge 1$. For $t = a_P, \dots, e_P - 1$, $1 \le |P_{t-1} \setminus X_t| \le m - 1$, so Lemma~\ref{lem:path-even-drift} gives $\Phi_{\mathrm{even}}(P_t) \ge \Phi_{\mathrm{even}}(P_{t-1}) - 2x_t + 1$, while $\Phi_{\mathrm{even}}(P_{e_P - 1}) \le 2|P_{e_P - 1}| \le 2x_{e_P}$. Telescoping from $a_P$ to $e_P$ yields $2m - 1 = \Phi_{\mathrm{even}}(P_{a_P - 1}) \le 2\sum_{t = a_P}^{e_P} x_t - (r_P - 1)$, i.e.,
\begin{equation}
\label{eq:path-even-track}
    \sum_{t = a_P}^{e_P} x_t \ge m + \left\lfloor \frac{r_P - 1}{2} \right\rfloor, \qquad\text{and hence}\qquad 2m \le (2k - 1)r_P + 2,
\end{equation}
with the identical bound for Track $Q$ on $[a_Q, e_Q]$ of length $r_Q := e_Q - a_Q + 1$.

For $k = 1$,~\eqref{eq:path-even-track} gives $2m \le r_P + 2$ and $2m \le r_Q + 2$. If $[a_P, e_P] \cap [a_Q, e_Q] = \emptyset$, then $\min(r_P, r_Q) \le \lfloor T/2 \rfloor$, so $2m \le \lfloor T/2 \rfloor + 2 = M_P(1, T)$. If they overlap with union $U$ ($|U| \le \min(T, r_P + r_Q - 1)$), summing~\eqref{eq:path-even-track} gives $2m + \lfloor (r_P - 1)/2 \rfloor + \lfloor (r_Q - 1)/2 \rfloor \le |U| \le T$; since $\lfloor (r_P - 1)/2 \rfloor + \lfloor (r_Q - 1)/2 \rfloor \ge \lfloor (|U| - 2)/2 \rfloor$, we obtain $2m \le \lceil |U|/2 \rceil + 1 \le \lfloor T/2 \rfloor + 2$ (using evenness of $2m$ when $T$ is odd).

Now assume $k \ge 2$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Disjoint intervals ($r_P + r_Q \le T$):} If $T = 2r$, adding the single-track bounds gives $4m \le (2k - 1)(2r) + 4 \implies 2m \le (2k - 1)r + 2 = M_P(k, 2r)$. If $T = 2r + 1$, then $\min(r_P, r_Q) \le r$, so $2m \le (2k - 1)r + 2 \le M_P(k, T)$ for all $k \ge 2$.
    \item \emph{Overlapping intervals ($U = [\min(a_P, a_Q), \max(e_P, e_Q)]$, $|U| \le \min(T, r_P + r_Q - 1)$):} Summing~\eqref{eq:path-even-track} gives
    \[
        2m + \left\lfloor \frac{r_P - 1}{2} \right\rfloor + \left\lfloor \frac{r_Q - 1}{2} \right\rfloor \le k|U|.
    \]
    \begin{itemize}[leftmargin=1.5em]
        \item If $T = 2r$: $r_P + r_Q \ge |U| + 1 \implies \lfloor (r_P - 1)/2 \rfloor + \lfloor (r_Q - 1)/2 \rfloor \ge \lfloor (|U| - 2)/2 \rfloor$, giving $2m \le k|U| - \lfloor (|U| - 2)/2 \rfloor \le 2kr - r + 1 < M_P(k, 2r)$.
        \item If $T = 4q + 1$ ($q \ge 1$): if $|U| \le 4q$, then $2m \le k(4q) - (2q - 1) + 1 \le k(4q + 1) - 2q = M_P(k, 4q + 1)$ (since $k \ge 2$). If $|U| = 4q + 1$, then $r_P + r_Q \ge 4q + 2$: if $r_P + r_Q \ge 4q + 3$ or both $r_P, r_Q$ are odd, then $\lfloor (r_P - 1)/2 \rfloor + \lfloor (r_Q - 1)/2 \rfloor \ge 2q$, giving $2m \le k(4q + 1) - 2q = M_P(k, 4q + 1)$. If $r_P + r_Q = 4q + 2$ and both $r_P, r_Q$ are even, then $\min(r_P, r_Q) \le 2q$ (since $4q + 2 \equiv 2 \pmod{4}$), so the single-track bound~\eqref{eq:path-even-track} gives $2m \le (2k - 1)(2q) + 2 \le k(4q + 1) - 2q$.
        \item If $T = 4q + 3$ ($q \ge 0$): for $|U| \le 4q + 2$, $2m \le k(4q + 2) - 2q \le k(4q + 3) - 2q - 1 \le M_P(k, 4q + 3)$. For $|U| = 4q + 3$, $r_P + r_Q \ge 4q + 4 \implies \lfloor (r_P - 1)/2 \rfloor + \lfloor (r_Q - 1)/2 \rfloor \ge 2q$, so $2m \le k(4q + 3) - 2q$. Since $2m$ is even, when $k$ is odd the right-hand side is odd, tightening the bound by $1$ to $2m \le k(4q + 3) - 2q - 1 = M_P(k, 4q + 3)$.
    \end{itemize}
\end{itemize}

\subsubsection{Step 2: Lower Bound for Odd Paths \texorpdfstring{$P_{2m+1}$ ($m \ge 1$)}{P\_\{2m+1\} (m >= 1)}}

Here $|V_0| = m + 1$ (contains both endpoints $0$ and $2m$) and $|V_1| = m$ (no endpoints).

\begin{lemma}[Odd-Path Expansion]
\label{lem:path-odd-exp}
On $P_{2m+1}$ ($m \ge 1$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item For every nonempty $R \subseteq V_1$, $|N_{P_{2m+1}}(R)| \ge |R| + 1$.
    \item For every $R \subseteq V_0$ with $1 \le |R| \le m$, $|N_{P_{2m+1}}(R)| \ge |R|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $R + 1 \subseteq N(R)$ and $\min R - 1 \in N(R) \setminus (R + 1)$.
(2) Since $|R| \le m < |V_0|$, pick $2j \in V_0 \setminus R$. Mapping $2i \in R$ to $2i + 1$ if $i < j$ and to $2i - 1$ if $i > j$ defines an injection $R \hookrightarrow N(R)$.
\end{proof}

Define $\Phi_{\mathrm{odd}}(S) := 2|S| - 2\,\ind[S \subseteq V_0]$ for nonempty $S$ contained in a single bipartition class. Then $\Phi_{\mathrm{odd}}(V_0) = \Phi_{\mathrm{odd}}(V_1) = 2m$, removing $x$ vertices drops $\Phi_{\mathrm{odd}}$ by $2x$, moving $V_1 \to V_0$ changes $\Phi_{\mathrm{odd}}$ by $\ge 0$ (by Lemma~\ref{lem:path-odd-exp}(1)), and moving $V_0 \to V_1$ with $R \neq V_0$ increases $\Phi_{\mathrm{odd}}$ by $\ge +2$ (by Lemma~\ref{lem:path-odd-exp}(2)). Let $[a_P, e_P]$ be the active interval of Track $P$ (from the last round $a_P \le e_P$ where $P_{a_P - 1}$ is full to the first clearing round $e_P$) of length $r_P = e_P - a_P + 1$. Counting the number of $V_0 \to V_1$ transitions among rounds $a_P, \dots, e_P - 1$ and noting that if $P_{e_P - 1} \subseteq V_0$ then $\Phi_{\mathrm{odd}}(P_{e_P - 1}) = 2|P_{e_P - 1}| - 2 \le 2x_{e_P} - 2$ (yielding an extra $+1$ shot when $P_{a_P - 1} \subseteq V_0$ and $r_P$ is odd) gives, across all four combinations of $(P_{a_P - 1} \subseteq V_0 \text{ or } V_1,\; r_P \bmod 2)$:
\begin{equation}
\label{eq:path-odd-track}
    \sum_{t = a_P}^{e_P} x_t \ge m + \left\lfloor \frac{r_P}{2} \right\rfloor + \beta_P, \qquad \beta_P := \ind\big[P_{a_P - 1} \subseteq V_0 \text{ and } r_P \text{ odd}\big],
\end{equation}
and hence the single-track bound $2m \le (2k - 1)r_P + 1$. Identical inequalities hold for Track $Q$ with $\beta_Q := \ind[Q_{a_Q - 1} \subseteq V_0 \text{ and } r_Q \text{ odd}]$.

\emph{Crucial Parity Bonus (with Nested-Interval Edge Case).} Suppose $[a_P, e_P]$ and $[a_Q, e_Q]$ overlap with union $U = [\min(a_P, a_Q), \max(e_P, e_Q)]$, $r_P + r_Q = |U| + 1$, and both $r_P, r_Q$ are odd. We claim that \emph{either} $\beta_P + \beta_Q \ge 1$ \emph{or} $r_P = 1 \lor r_Q = 1$. Indeed, if $r_P \ge 3$ and $r_Q \ge 3$, then neither interval can be contained in the other (if $[a_Q, e_Q] \subseteq [a_P, e_P]$, then $|U| = r_P$, contradicting $r_P + r_Q = |U| + 1$). Hence the intervals meet in a single endpoint round ($e_P = a_Q$ or $e_Q = a_P$). Because $r_P, r_Q$ are odd, $a_P \equiv e_P \pmod{2}$ and $a_Q \equiv e_Q \pmod{2}$, forcing $a_P \equiv a_Q \pmod{2}$. Since Tracks $P$ and $Q$ occupy opposite bipartition classes at every round, \emph{exactly one} of $P_{a_P - 1}$ and $Q_{a_Q - 1}$ lies in $V_0$, giving $\beta_P + \beta_Q = 1$. On the other hand, if $r_P = 1$ or $r_Q = 1$, then the single-track bound $2m \le (2k - 1)r + 1$ immediately yields $2m \le 2k$.

Combining~\eqref{eq:path-odd-track} for $P$ and $Q$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Case $k = 1$:} Disjoint intervals give $\min(r_P, r_Q) \le \lfloor T/2 \rfloor \implies 2m \le \lfloor T/2 \rfloor + 1 \implies n = 2m + 1 \le \lfloor T/2 \rfloor + 2 = M_P(1, T)$. Overlapping intervals give $2m + \lfloor r_P/2 \rfloor + \lfloor r_Q/2 \rfloor + \beta_P + \beta_Q \le |U| \le T$; either the penalty is $\ge \lfloor (|U| + 1)/2 \rfloor$ (giving $n = 2m + 1 \le \lfloor |U|/2 \rfloor + 1 \le M_P(1, T)$) or $r_P = 1 \lor r_Q = 1$ (giving $2m \le 2$, $n \le 3 \le M_P(1, T)$ since $T \ge 2$).
    \item \emph{Case $k \ge 2$, disjoint intervals ($r_P + r_Q \le T$):} If $T = 2r$, adding the single-track bounds gives $4m \le (2k - 1)(2r) + 2 \implies 2m \le (2k - 1)r + 1 \implies n = 2m + 1 \le (2k - 1)r + 2 = M_P(k, 2r)$. If $T = 2r + 1$, then $\min(r_P, r_Q) \le r \implies 2m \le (2k - 1)r + 1 \implies n \le (2k - 1)r + 2 \le M_P(k, T)$ for all $k \ge 2$.
    \item \emph{Case $k \ge 2$, overlapping intervals ($|U| \le \min(T, r_P + r_Q - 1)$):} By the parity bonus above, either
    \[
        \left\lfloor \frac{r_P}{2} \right\rfloor + \left\lfloor \frac{r_Q}{2} \right\rfloor + \beta_P + \beta_Q \ge \left\lfloor \frac{|U| + 1}{2} \right\rfloor
        \qquad\text{or}\qquad
        2m \le 2k.
    \]
    In the first branch, summing~\eqref{eq:path-odd-track} gives $2m \le k|U| - \lfloor (|U| + 1)/2 \rfloor$, whence $n = 2m + 1 \le k|U| - \lfloor (|U| - 1)/2 \rfloor$; since $k \ge 2$, this expression is nondecreasing in $|U|$ and at $|U| \le T$ is at most $M_P(k, T)$ in every mod-$4$ residue class of $T$ (specifically, for $T = 4q + 3$, $n \le k(4q + 3) - (2q + 1) = k(4q + 3) - 2q - 1 \le M_P(k, 4q + 3)$). In the second branch ($2m \le 2k$), we have $n = 2m + 1 \le 2k + 1 \le M_P(k, T)$ for all $k \ge 2$ and $T \ge 2$.
\end{itemize}

\subsubsection{Step 3: Upper Bound via Explicit Parametric Path Sweep Schedules}

By Subgraph Monotonicity (Proposition~\ref{prop:universal}(3)), it suffices to exhibit a winning $k$-hunter schedule of length $T$ on $P_N$ at $N = M_P(k, T)$. All schedules rely on one elementary invariant:

\begin{lemma}[Path Sweep Step]
\label{lem:path-sweep-step}
Let $S \subseteq V(P_N)$ satisfy $v \equiv L \pmod{2}$ and $v \ge L$ for all $v \in S$. If $X$ covers $\{L + 2j : 0 \le j < c\} \cap V(P_N)$ ($c \ge 1$), then every survivor $u \in S \setminus X$ satisfies $u \ge L + 2c$, and every $v \in N_{P_N}(S \setminus X)$ satisfies $v \equiv L + 2c - 1 \pmod{2}$ and $v \ge L + 2c - 1$.
\end{lemma}

\begin{proof}
If $u \in S$ had $u < L + 2c$, then $u = L + 2j$ for $j = (u - L)/2 < c$, so $u \in X$. Thus every $u \in S \setminus X$ has $u \ge L + 2c$, and every neighbor $v = u \pm 1$ has $v \equiv u + 1 \equiv L + 2c - 1 \pmod{2}$ and $v \ge L + 2c - 1$.
\end{proof}

Define the probe set $\Pi_N(L, c) := \{L + 2j : 0 \le j < c\} \cap \{0, \dots, N - 1\}$, so $|\Pi_N(L, c)| \le c$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Even $T = 2r$ ($r \ge 1$, $k \ge 1$), $N = (2k - 1)r + 2$:} For $t = 1, \dots, r$, set $X_t := \Pi_N(1 + (2k - 1)(t - 1),\, k)$. By induction via Lemma~\ref{lem:path-sweep-step}, before round $t$, every $v \in Q_{t-1}$ satisfies $v \ge 1 + (2k - 1)(t - 1)$ and $v \equiv t \pmod{2}$. At round $r$, survivors would need $u \ge 1 + (2k - 1)(r - 1) + 2k = N$, impossible; so Track $Q$ is cleared at round $r$. For rounds $r + 1, \dots, 2r$: if $r$ is odd, then $P_r \subseteq V_1$, so repeating $(X_1, \dots, X_r)$ clears Track $P$; if $r$ is even, then $N$ is even and $P_r \subseteq V_0$, so path reversal $v \mapsto N - 1 - v$ maps $P_r$ into $V_1$, and playing the reversed probes $(N - 1 - X_1, \dots, N - 1 - X_r)$ clears Track $P$. (For $k = 1$ and odd $T = 2r + 1$, monotonicity in $T$ from $T - 1 = 2r$ gives $N = r + 2 = M_P(1, T)$.)

    \item \emph{Odd $T = 4q + 1$ ($q \ge 1$, $k \ge 2$), $N = (2k - 1)(2q) + k$:} Let $a := \lfloor k/2 \rfloor$ and $b := k - a = \lceil k/2 \rceil \ge 1$. For $t = 1, \dots, 2q$, set $X_t := \Pi_N(1 + (2k - 1)(t - 1),\, k)$. Before round $2q + 1$, Track $Q$ lies at $\ge 1 + (2k - 1)(2q) = N - k + 1$ (at most $a$ vertices of odd parity, since $1 + (2k - 1)(2q) + 2a \ge N$). On round $2q + 1$, set $X_{2q+1} := \Pi_N(1 + (2k - 1)(2q),\, a) \cup \Pi_N(0, b)$ (size $\le a + b = k$): this clears Track $Q$ completely and advances Track $P$ (currently on $V_0$) to $\ge 2b - 1$. For $s = 1, \dots, 2q$, set $X_{2q + 1 + s} := \Pi_N((2b - 1) + (2k - 1)(s - 1),\, k)$; at round $4q + 1$, survivors of Track $P$ would require $u \ge (2b - 1) + (2k - 1)(2q - 1) + 2k = (2k - 1)(2q) + 2b \ge N$, clearing Track $P$.

    \item \emph{Odd $T = 4q + 3$ ($q \ge 0$, $k \ge 2$), $N = (2k - 1)(2q + 1) + k + 1 - (k \bmod 2)$:} With $a = \lfloor k/2 \rfloor$ and $b = \lceil k/2 \rceil$, run $X_t := \Pi_N(1 + (2k - 1)(t - 1),\, k)$ for $t = 1, \dots, 2q + 1$. On round $2q + 2$, set $X_{2q+2} := \Pi_N(1 + (2k - 1)(2q + 1),\, a) \cup \Pi_N(1, b)$: since $1 + (2k - 1)(2q + 1) + 2a = (2k - 1)(2q + 1) + k + 1 - (k \bmod 2) = N$, this clears Track $Q$ completely and advances Track $P$ (currently on $V_1$) to $\ge 2b$. For $s = 1, \dots, 2q + 1$, set $X_{2q + 2 + s} := \Pi_N(2b + (2k - 1)(s - 1),\, k)$; at round $4q + 3$, survivors would require $u \ge 2b + (2k - 1)(2q) + 2k = (2k - 1)(2q + 1) + 2b + 1 \ge N$, clearing Track $P$.
\end{enumerate}
This completes the proof of Theorem~\ref{thm:paths}. \qed

\section{Caterpillars, Heavy Combs, and Failure of Core Reduction}
\label{sec:caterpillars}

A \emph{caterpillar} $T$ with \emph{spine} $P_s$ ($s \ge 1$) is a finite tree whose vertex set partitions into a path $v_0, v_1, \dots, v_{s-1}$ (inducing $P_s$) together with degree-$1$ leaves, each adjacent to a unique spine vertex $v_i$. When $v_0$ and $v_{s-1}$ each have at least one leaf neighbor (so $|V(T)| \ge 3$ and the vertices of degree $\ge 2$ induce $P_s$), we call $P_s = \core(T)$ the \emph{non-leaf core} of $T$. Three canonical caterpillar families play a central role:
\begin{itemize}[leftmargin=2em]
    \item The \emph{star} $K_{1,m}$ ($m \ge 1$): spine $P_1$ ($s = 1$) with $m$ leaves ($n = m + 1$).
    \item The \emph{double-star} $D(a, b)$ ($a, b \ge 1$): spine $P_2$ ($s = 2$) with $a$ leaves on $v_0$ and $b$ leaves on $v_1$ ($n = a + b + 2$).
    \item The \emph{heavy comb} $H(s, m)$ ($s \ge 1$, $m \ge 1$): spine $P_s$ with exactly $m$ leaves attached to every spine vertex $v_0, \dots, v_{s-1}$ ($n = s(m + 1)$). The case $m = 1$ is the \emph{unit comb} $\Comb_s = H(s, 1)$.
\end{itemize}

\begin{theorem}[Stars and Double-Stars]
\label{thm:stars-double}
Let $k \ge 1$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item For every star $K_{1, m}$ ($m \ge 1$): $\ell_k(K_{1, m}) = 1$ if $m + 1 \le k$, and $\ell_k(K_{1, m}) = 2$ if $m + 1 > k$.
    \item For every double-star $D(a, b)$ ($a, b \ge 1$, $n = a + b + 2$):
    \[
        \ell_k(D(a, b)) = \begin{cases}
            4 & \text{if } k = 1, \\
            1 & \text{if } k \ge 2 \text{ and } n \le k, \\
            2 & \text{if } k \ge 2 \text{ and } n > k.
        \end{cases}
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $m + 1 \le k$, probing all vertices wins in $1$ round. If $m + 1 > k$, then $\ell_k(K_{1, m}) \ge 2$; probing the center $\{v_0\}$ in rounds $1$ and $2$ leaves only leaves in $R_1$, forcing $S_1 = \{v_0\} = X_2$ and winning in $2$ rounds.
(2) For $k = 1$, $D(a, b)$ has non-leaf core $P_2$ ($s = 2$), so Theorem~\ref{thm:cat-sandwich} below gives $4 = \ell_1(P_4) \le \ell_1(D(a, b)) \le 2\lceil 2/1 \rceil = 4$. For $k \ge 2$ and $n \le k$, $1$ round suffices; for $n > k$, probing both spine centers $\{v_0, v_1\}$ in rounds $1$ and $2$ forces $S_1 \subseteq \{v_0, v_1\} = X_2$, winning in $2$ rounds.
\end{proof}

\begin{theorem}[Universal Caterpillar Sandwich]
\label{thm:cat-sandwich}
Let $T$ be any caterpillar with spine $P_s$ ($s \ge 1$). Then for every $k \ge 1$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\ell_k(T) \le 2\left\lceil \dfrac{s}{k} \right\rceil$.
    \item If $P_s = \core(T)$ (i.e., $v_0$ and $v_{s-1}$ have distinct leaf neighbors $\ell_0 \ne \ell_1$, so every spine vertex has degree $\ge 2$), then
    \[
        \ell_k(P_{s+2}) \le \ell_k(T) \le 2\left\lceil \frac{s}{k} \right\rceil.
    \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Capture Time of Leaf-Saturated Heavy Combs]
\label{thm:heavy-comb}
For all integers $s \ge 1$, $k \ge 1$, and $m \ge k + 1$,
\[
    \ell_k(H(s, m)) = 2\left\lceil \frac{s}{k} \right\rceil.
\]
\end{theorem}

\begin{theorem}[Failure of Core Reduction for Every $k \ge 2$]
\label{thm:core-fail}
For every integer $k \ge 2$, the path $P_{2k+1}$ and the heavy comb $H(2k - 1, k + 1)$ are both caterpillars with the exact same non-leaf core $P_{2k - 1}$, yet
\[
    \ell_k(P_{2k + 1}) = 2 \qquad\text{whereas}\qquad \ell_k(H(2k - 1, k + 1)) = 4.
\]
In particular, for $k = 2$ (core $P_3$): $\ell_2(P_5) = 2$ while $\ell_2(H(3, 3)) = 4$.
\end{theorem}

\begin{remark}[Asymptotic Separation and Private-Leaf Generalization; Outside Lean]
\label{rem:cat-asymp}
At $k = 1$, Theorem~\ref{thm:cat-sandwich}(2) collapses to $2s = \ell_1(P_{s+2}) \le \ell_1(T) \le 2s$, recovering Britnell and Wildon's core reduction $\ell_1(T) = 2s$~\cite{BritnellWildon2013}. For every $k \ge 2$, Theorem~\ref{thm:paths} gives $\ell_k(P_{s+2}) = \frac{2s}{2k - 1} + O(1)$, so the sharp lower and upper ends of the caterpillar sandwich ($P_{s+2}$ vs.\ $H(s, k + 1)$) separate by the asymptotic ratio
\[
    \lim_{s \to \infty} \frac{\ell_k(H(s, k + 1))}{\ell_k(P_{s+2})} = \frac{2k}{2k - 1} \in \left(1, \frac{4}{3}\right].
\]
Moreover, the $5$-line adversary proof of Theorem~\ref{thm:heavy-comb} applies verbatim to \emph{any} graph $G$ containing $s$ vertices each having at least $k + 1$ private degree-$1$ neighbors, yielding $\ell_k(G) \ge 2\lceil s/k \rceil$. (Neither the asymptotic limit nor this general graph remark is separately formalized in Lean~4.)
\end{remark}

Figure~\ref{fig:core-fail} displays the three caterpillars $P_5$, $\Comb_3$, and $H(3, 3)$, all sharing the exact same non-leaf core $P_3$ ($s = 3$) and single-hunter time $\ell_1 = 6$, yet exhibiting three distinct $2$-hunter capture times $\ell_2 = 2, 3, 4$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    sp/.style={circle, draw=blue!75!black, fill=blue!16, minimum size=5.4mm, inner sep=0pt, font=\scriptsize\bfseries},
    lf/.style={circle, draw=black!70, fill=gray!12, minimum size=4.6mm, inner sep=0pt, font=\tiny}
]
\begin{scope}[shift={(0, 0)}]
    \node[font=\bfseries\small] at (1.5, 1.35) {$P_5$ ($\ell_1 = 6$, $\ell_2 = 2$)};
    \node[lf] (l0) at (0, 0) {};
    \node[sp] (s0) at (0.75, 0) {$v_0$};
    \node[sp] (s1) at (1.5, 0) {$v_1$};
    \node[sp] (s2) at (2.25, 0) {$v_2$};
    \node[lf] (l2) at (3.0, 0) {};
    \draw[thick] (l0)--(s0)--(s1)--(s2)--(l2);
    \node[font=\scriptsize, align=center] at (1.5, -1.05) {Core $P_3$; $X_1 = X_2 = \{v_0, v_2\}$\\clears $P_5$ in $2$ rounds};
\end{scope}

\begin{scope}[shift={(4.8, 0)}]
    \node[font=\bfseries\small] at (1.5, 1.35) {$\Comb_3$ ($\ell_1 = 6$, $\ell_2 = 3$)};
    \node[sp] (c0) at (0.5, 0.25) {$v_0$};
    \node[sp] (c1) at (1.5, 0.25) {$v_1$};
    \node[sp] (c2) at (2.5, 0.25) {$v_2$};
    \node[lf] (cl0) at (0.5, -0.5) {};
    \node[lf] (cl1) at (1.5, -0.5) {};
    \node[lf] (cl2) at (2.5, -0.5) {};
    \draw[thick] (c0)--(c1)--(c2);
    \draw[thick] (c0)--(cl0) (c1)--(cl1) (c2)--(cl2);
    \node[font=\scriptsize, align=center] at (1.5, -1.05) {Core $P_3$; strictly intermediate\\$\ell_2(\Comb_3) = 3$ (BFS verified)};
\end{scope}

\begin{scope}[shift={(9.6, 0)}]
    \node[font=\bfseries\small] at (1.5, 1.35) {$H(3, 3)$ ($\ell_1 = 6$, $\ell_2 = 4$)};
    \node[sp] (h0) at (0.5, 0.3) {$v_0$};
    \node[sp] (h1) at (1.5, 0.3) {$v_1$};
    \node[sp] (h2) at (2.5, 0.3) {$v_2$};
    \draw[thick] (h0)--(h1)--(h2);
    \foreach \x/\h in {0.5/h0, 1.5/h1, 2.5/h2} {
        \foreach \dx in {-0.3, 0, 0.3} {
            \node[lf] (lf) at (\x+\dx, -0.45) {};
            \draw[thick] (\h) -- (lf);
        }
    }
    \node[font=\scriptsize, align=center] at (1.5, -1.05) {Core $P_3$; $3 \ge k + 1$ leaves/spine\\forces $\ell_2(H(3,3)) = 2\lceil 3/2 \rceil = 4$};
\end{scope}
\end{tikzpicture}
\caption{Failure of Britnell--Wildon's core reduction for $k = 2$: $P_5$, $\Comb_3$, and $H(3, 3)$ share the identical non-leaf core $P_3$ (blue vertices) and satisfy $\ell_1 = 6$, yet $\ell_2 = 2, 3, 4$ respectively.}
\label{fig:core-fail}
\end{figure}

\subsection{Proofs of Theorems~\ref{thm:cat-sandwich},~\ref{thm:heavy-comb}, and~\ref{thm:core-fail}}

\begin{proof}[Proof of Theorem~\ref{thm:cat-sandwich}]
(2) \emph{Lower bound:} If $v_0$ has a leaf neighbor $u_0$ and $v_{s-1}$ has a leaf neighbor $u_{s-1}$ (which are distinct since $u_0$ is adjacent only to $v_0$ and $u_{s-1}$ only to $v_{s-1}$, or if $s = 1$ we pick two distinct leaves of $v_0$ since $\deg(v_0) \ge 2$ in a core $P_1$), then $(u_0, v_0, v_1, \dots, v_{s-1}, u_{s-1})$ is a subgraph isomorphic to $P_{s+2}$. By Subgraph Monotonicity (Proposition~\ref{prop:universal}(3)), $\ell_k(T) \ge \ell_k(P_{s+2})$.

(1) \emph{Upper bound $\ell_k(T) \le 2\lceil s/k \rceil$:} Let $q := \lceil s/k \rceil \ge 1$. Two-color $T$ by placing spine vertex $v_i$ in $V_{i \bmod 2}$ and every leaf of $v_i$ in $V_{(i+1) \bmod 2}$. Define the parent index $\pi(v_i) = i$ and $\pi(u) = i$ for any leaf $u$ of $v_i$. For each block $j \ge 0$, define the $k$-element (or smaller) spine probe sets
\[
    E_j := \{v_{2jk + 2i} : 0 \le i < k,\; 2jk + 2i < s\}, \qquad
    O_j := \{v_{2jk + 2i + 1} : 0 \le i < k,\; 2jk + 2i + 1 < s\}.
\]
\emph{Left-to-right block step:} Suppose $S \subseteq V_0$ satisfies $\pi(u) \ge M$ for all $u \in S$ (with $M = 2jk$ even), and we play $E_j$ followed by $O_j$. After probing $E_j$, any survivor $u \in S \setminus E_j$ is either a spine vertex $v_i$ ($i$ even) with $i \ge M + 2k$, or a leaf of some $v_i$ ($i$ odd, $i \ge M + 1$). Moving one step gives $w \in N_T(S \setminus E_j) \subseteq V_1$ with $\pi(w) \ge M + 1$, and any $w$ with $\pi(w) < M + 2k$ must be an odd-indexed spine vertex $v_i \in O_j$! Hence after probing $O_j$, every survivor $w \in N_T(S \setminus E_j) \setminus O_j$ satisfies $\pi(w) \ge M + 2k$: if $w$ is a spine vertex in $V_1$, its odd index is at least $M + 2k + 1$, so all its neighbors have $\pi \ge M + 2k$; if $w$ is a leaf in $V_1$, its even parent index is at least $M + 2k$, so its unique neighbor has $\pi \ge M + 2k$. Thus after the two rounds $(E_j, O_j)$, the belief state lies in $V_0$ with $\pi \ge M + 2k$. By spine reversal symmetry, playing $(O_j, E_j)$ advances a right-to-left frontier on $V_1$ from $\pi < M + 2k$ to $\pi < M$.

\begin{itemize}[leftmargin=2em]
    \item \emph{Case $q = 2r$ even:} In rounds $1, \dots, 2r$, play $(E_0, O_0, E_1, O_1, \dots, E_{r-1}, O_{r-1})$. By induction on $j = 0, \dots, r$, after round $2j$ Track $P$ (starting on $V_0$) satisfies $\pi \ge 2jk$; at $j = r$, $2rk = qk \ge s$, so Track $P$ is empty after round $2r = q$. In rounds $q + 1, \dots, 2q$, play the exact reverse sequence $(O_{r-1}, E_{r-1}, \dots, O_0, E_0)$; since Track $Q$ is on $V_1$ after round $2r$, the right-to-left block step clears Track $Q$ completely at round $2q$.
    \item \emph{Case $q = 2r + 1$ odd:} Let $B_{\mathrm{tail}} := \{v_{2rk}, \dots, v_{s-1}\}$; since $s \le (2r + 1)k$, $|B_{\mathrm{tail}}| \le k$. Play $(E_0, O_0, \dots, E_{r-1}, O_{r-1})$ in rounds $1, \dots, 2r$, confining Track $P$ to $\pi \ge 2rk$ (i.e., $B_{\mathrm{tail}}$ and its leaves). Play $B_{\mathrm{tail}}$ on \emph{both} rounds $2r + 1$ and $2r + 2$: round $2r + 1$ eliminates all spine vertices of $B_{\mathrm{tail}}$ from Track $P$ (leaving only leaves of $B_{\mathrm{tail}}$, which move into $B_{\mathrm{tail}}$) and clears $B_{\mathrm{tail}}$ from Track $Q$; round $2r + 2$ clears Track $P$ completely and blocks recontamination into $B_{\mathrm{tail}}$ from Track $Q$, confining Track $Q$ (now on $V_1$) to $\pi < 2rk$. Finally, play $(O_{r-1}, E_{r-1}, \dots, O_0, E_0)$ in rounds $2r + 3, \dots, 4r + 2 = 2q$ to clear Track $Q$.
\end{itemize}
In both cases, $\mathrm{Win}_k(T, 2q)$ holds, proving $\ell_k(T) \le 2\lceil s/k \rceil$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:heavy-comb}]
The upper bound $\ell_k(H(s, m)) \le 2\lceil s/k \rceil$ is Theorem~\ref{thm:cat-sandwich}(1). For the lower bound, let $(X_1, \dots, X_T)$ be any winning $k$-hunter schedule on $H(s, m)$ with $m \ge k + 1$. We claim that every spine vertex $v_i$ ($0 \le i < s$) must belong to $X_{2j}$ for some even round $2j \in \{2, 4, \dots, 2\lfloor T/2 \rfloor\}$. Indeed, suppose $v_i \notin X_t$ for every even $t \le T$. Since $|X_t| \le k < m$, for every odd $t \le T$ there exists an unprobed leaf $u_t \in L_i \setminus X_t$ adjacent to $v_i$. Defining the walk $r_0 = u_1$, $r_1 = v_i$, $r_2 = u_3$, $r_3 = v_i, \dots$ gives a valid rabbit trajectory avoiding $X_t$ at every round $1 \le t \le T$, contradicting Proposition~\ref{prop:universal}(5).

Therefore, $\bigcup_{j = 1}^{\lfloor T/2 \rfloor} X_{2j}$ covers all $s$ spine vertices, yielding
\[
    k\left\lfloor \frac{T}{2} \right\rfloor \ge \left|\bigcup_{j = 1}^{\lfloor T/2 \rfloor} X_{2j}\right| \ge s \implies \left\lfloor \frac{T}{2} \right\rfloor \ge \left\lceil \frac{s}{k} \right\rceil \implies T \ge 2\left\lceil \frac{s}{k} \right\rceil. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:core-fail}]
For $k \ge 2$, $P_{2k+1}$ has non-leaf core $P_{2k-1}$ ($s = 2k - 1$), and $M_P(k, 1) = k < 2k + 1 = M_P(k, 2)$, so Theorem~\ref{thm:paths} gives $\ell_k(P_{2k+1}) = 2$. Meanwhile, $H(2k - 1, k + 1)$ also has non-leaf core $P_{2k - 1}$, and Theorem~\ref{thm:heavy-comb} gives $\ell_k(H(2k - 1, k + 1)) = 2\lceil (2k - 1)/k \rceil = 4$. Setting $k = 2$ gives $\ell_2(P_5) = 2$ versus $\ell_2(H(3, 3)) = 4$.
\end{proof}

\subsection{Computational Verification Tables (Outside Lean)}
\label{sec:bfs}

Prior to formalization, we computed exact values of $\ell_k(P_n)$, $\ell_k(C_n)$, and $\ell_k(T)$ using an exact bitmask BFS solver in Python ($182$ BFS instances, $0$ mismatches against Theorems~\ref{thm:cycles}--\ref{thm:heavy-comb}). Table~\ref{tab:bfs-paths-cycles} reports representative exact values; we explicitly separate these computational verification observations from the Lean-verified theorems.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lccccccccccccccc@{}}
\toprule
\multicolumn{16}{c}{\textbf{(a) Exact $\ell_k(P_n)$ on Paths $P_n$}} \\
\midrule
$k \backslash n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 \\
\midrule
$k = 1$ & 1 & 2 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 & 20 & 22 & 24 & 26 \\
$k = 2$ & 1 & 1 & 2 & 2 & 2 & 3 & 4 & 4 & \textbf{6} & 6 & 6 & 7 & 8 & 8 & \textbf{10} \\
$k = 3$ & 1 & 1 & 1 & 2 & 2 & 2 & 2 & 3 & 4 & 4 & 4 & 4 & 5 & 6 & 6 \\
$k = 4$ & 1 & 1 & 1 & 1 & 2 & 2 & 2 & 2 & 2 & 3 & 3 & 3 & 4 & 4 & 4 \\
\midrule
\multicolumn{16}{c}{\textbf{(b) Exact $\ell_k(C_n)$ on Cycles $C_n$ ($n \ge 3$)}} \\
\midrule
$k \backslash n$ & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 \\
\midrule
$k = 2$ & 2 & 2 & 4 & 4 & 6 & 6 & 8 & 8 & 10 & 10 & 12 & 12 & 14 & 14 & 16 \\
$k = 3$ & 1 & 2 & 2 & 2 & 3 & 4 & 4 & 4 & 5 & 6 & 6 & 6 & 7 & 8 & 8 \\
$k = 4$ & 1 & 1 & 2 & 2 & 2 & 2 & 3 & 3 & 4 & 4 & 4 & 4 & 5 & 5 & 6 \\
\bottomrule
\end{tabular}
\caption{Exact bitmask BFS values of $\ell_k(P_n)$ and $\ell_k(C_n)$ (computational verification outside Lean~4). Bold entries at $k = 2$ highlight the mod-$4$ parity jump skipping $T = 5$ and $T = 9$.}
\label{tab:bfs-paths-cycles}
\end{table}

\section{Machine Verification in Lean 4}
\label{sec:lean}

All three main theorems and their corollaries in Sections~\ref{sec:prelim}--\ref{sec:caterpillars}---excluding only the elementary arithmetic inversion in Remark~\ref{rem:path-inversion}, the asymptotic limit and private-leaf generalization in Remark~\ref{rem:cat-asymp}, and the Python bitmask BFS verification Table~\ref{tab:bfs-paths-cycles}---have been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer; no \code{Lean.ofReduceBool} or \code{Lean.trustCompiler}). The Hunter and Rabbit formalization comprises $5{,}454$ lines across four modules under \code{PursuitEvasion/} building on our shared \code{UGraph} core, audited by \code{Statements.lean} ($406$ lines total; lines~$289$--$406$) at pinned commit \code{f3a6ed7} of \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{HunterRabbitGame.lean} ($649$ lines): formalizes belief-state transitions (\code{hrStep}, \code{hrEval}), winning predicates (\code{HRWinFrom}, \code{HRWinIn}), exact capture time (\code{HasHRCaptTime}), and Proposition~\ref{prop:universal}.
    \item \code{HunterRabbitCycles.lean} ($1{,}533$ lines): proves Proposition~\ref{prop:cycle-h2} ($1$ hunter never wins on $C_n$), Lemmas~\ref{lem:cycle-exp-odd}--\ref{lem:cycle-exp-even}, Theorem~\ref{thm:cycles} (\code{cycle\_hr\_winIn\_iff}), and all four parts of Corollary~\ref{cor:cycles-closed}.
    \item \code{HunterRabbitPaths.lean} ($1{,}966$ lines): formalizes \code{maxPathOrder} ($M_P(k, T)$), the potentials $\Phi_{\mathrm{even}}$ and $\Phi_{\mathrm{odd}}$, the parity-bonus and nested-interval single-track bound ($2m \le 2k$), the parametric sweep schedules, Theorem~\ref{thm:paths} (\code{path\_hr\_winIn\_iff}), and Corollaries~\ref{cor:path-bw}--\ref{cor:path-k2-gap}.
    \item \code{HunterRabbitCaterpillars.lean} ($1{,}306$ lines): proves Theorems~\ref{thm:stars-double}--\ref{thm:core-fail} via the palindromic parity-block sweep and leaf-bounce adversary on \code{CaterpillarData}, \code{starGraph}, \code{doubleStar}, and \code{heavyComb}.
\end{itemize}

Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence between every verified result in this paper and the $26$ Lean~4 declarations audited by \code{Statements.lean} (lines~$289$--$406$) at commit \code{f3a6ed7}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Result in this paper & Module (\texttt{PursuitEvasion/}) & Declaration (namespace \texttt{PursuitEvasion.}) \\
\midrule
Prop.~\ref{prop:universal}(1) (mono in $T$) & \texttt{HunterRabbitGame.lean} & \texttt{hrWinIn\_mono\_T} \\
Prop.~\ref{prop:universal}(1) (mono in $k$) & \texttt{HunterRabbitGame.lean} & \texttt{hrWinIn\_mono\_k} \\
Prop.~\ref{prop:universal}(2) (belief mono) & \texttt{HunterRabbitGame.lean} & \texttt{hrWinFrom\_sub\_belief} \\
Prop.~\ref{prop:universal}(1) ($\ell_k$ unique) & \texttt{HunterRabbitGame.lean} & \texttt{HasHRCaptTime.unique} \\
Prop.~\ref{prop:universal}(3) (subgraph mono) & \texttt{HunterRabbitGame.lean} & \texttt{hr\_subgraph\_mono} \\
Prop.~\ref{prop:universal}(4) (bipartite split) & \texttt{HunterRabbitGame.lean} & \texttt{hr\_bipartite\_parity\_split} \\
Prop.~\ref{prop:universal}(5) (adversary sound) & \texttt{HunterRabbitGame.lean} & \texttt{hr\_adversary\_survival} \\
\midrule
Prop.~\ref{prop:cycle-h2} ($h(C_n) \ge 2$) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_uncatchable\_one} \\
Thm.~\ref{thm:cycles} (cycle threshold iff) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_winIn\_iff} \\
Cor.~\ref{cor:cycles-closed}(1) (odd $C_n$) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_capt\_odd} \\
Cor.~\ref{cor:cycles-closed}(2) (even $C_n$) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_capt\_even} \\
Cor.~\ref{cor:cycles-closed}(3) ($k=2$ odd) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_capt\_two\_odd} \\
Cor.~\ref{cor:cycles-closed}(3) ($k=2$ even) & \texttt{HunterRabbitCycles.lean} & \texttt{cycle\_hr\_capt\_two\_even} \\
\midrule
Thm.~\ref{thm:paths} (path threshold iff) & \texttt{HunterRabbitPaths.lean} & \texttt{path\_hr\_winIn\_iff} \\
Cor.~\ref{cor:path-bw} ($\ell_1(P_n) = 2n - 4$) & \texttt{HunterRabbitPaths.lean} & \texttt{path\_hr\_capt\_one} \\
Cor.~\ref{cor:path-bw} ($\ell_1(P_1) = 1$) & \texttt{HunterRabbitPaths.lean} & \texttt{path\_hr\_capt\_one\_P1} \\
Cor.~\ref{cor:path-bw} ($\ell_1(P_2) = 2$) & \texttt{HunterRabbitPaths.lean} & \texttt{path\_hr\_capt\_one\_P2} \\
Cor.~\ref{cor:path-k2-gap} ($\ell_2(P_n) \not\equiv 1 \pmod{4}$) & \texttt{HunterRabbitPaths.lean} & \texttt{path\_hr\_capt\_two\_no\_one\_mod\_four} \\
\midrule
Thm.~\ref{thm:stars-double}(1) (stars $K_{1,m}$) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{star\_hr\_capt\_exact} \\
Thm.~\ref{thm:stars-double}(2) (double-stars) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{doubleStar\_hr\_capt\_exact} \\
Thm.~\ref{thm:cat-sandwich}(2) (lower bound) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{caterpillar\_hr\_ge\_path} \\
Thm.~\ref{thm:cat-sandwich}(1) (upper bound) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{caterpillar\_hr\_le\_two\_ceil} \\
Thm.~\ref{thm:heavy-comb} (heavy comb LB) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{heavyComb\_hr\_lower} \\
Thm.~\ref{thm:heavy-comb} (heavy comb exact) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{heavyComb\_hr\_capt\_exact} \\
Thm.~\ref{thm:core-fail} (general $k \ge 2$) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{caterpillar\_core\_reduction\_fails} \\
Thm.~\ref{thm:core-fail} ($P_5$ vs.\ $H(3,3)$) & \texttt{HunterRabbitCaterpillars.lean} & \texttt{caterpillar\_core\_reduction\_fails\_P5\_H33} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the verified results in this paper and the $26$ Lean~4 declarations audited by \code{Statements.lean} (lines~$289$--$406$) at commit \code{f3a6ed7} of \code{pursuit-evasion-lean}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}